\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Foundations of quantitative transfer theory}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Foundations of Quantitative Transfer Theory: Obstruction Depth, Covering Width, and Sharp Rank Interpolation},
  pdfkeywords={matroids, rank interpolation, weak maps, covering width, obstruction depth}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\src}{\mathcal C}
\newcommand{\mat}{\mathcal M}
\newcommand{\lin}{\mathcal R}
\newcommand{\inc}{\mathcal L}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cH}{\mathcal H}
\newcommand{\cT}{\mathcal T}
\newcommand{\edgeall}{\mathcal E}
\newcommand{\Va}{V_{8}}
\DeclareMathOperator{\Cl}{Cl}
\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{Foundations of Quantitative Transfer Theory:\\[2pt]
Obstruction Depth, Covering Width,\\
and Sharp Rank Interpolation}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Given a matroid and any four subsets of its ground set, we construct
over any infinite field a matrix of the same total rank that preserves every
independent set and matches the four prescribed ranks. The matrix may
depend on the subsets. Five ranks can already be incompatible, as witnessed
by the V\'amos matroid. The proof reduces a minimal counterexample to six
membership classes and constructs subspaces from graphs on four vertices.
We interpret this threshold in a finite predicate language. Obstruction
depth counts the fewest conclusions in a separating implication.
Covering width counts the witnesses needed to handle every test of a
given order. For the direct sum of $t$ copies of the V\'amos matroid,
the depth remains five. The fractional widths at orders one and two
are $(5/4)^t$ and $(5/3)^t$, and the corresponding integral widths have
$t$-th roots tending to $5/4$ and $5/3$. The lower bounds allow arbitrary
linear witnesses of total rank $4t$ over the given field.
\end{abstract}


\section{Introduction}
Suppose a rank inequality holds for the columns of every matrix over a
field $K$. When does it hold for every matroid? A useful way to answer this
question is to ask which ranks one can keep fixed while increasing the
others. For instance, consider
\begin{equation}\label{eq:motivation}
 F\bigl(h(X_1),\ldots,h(X_s)\bigr)
 \le H\bigl(h(A_1),\ldots,h(A_d)\bigr),
\end{equation}
where $h$ is the rank function and $F$ is nondecreasing in each argument. To transfer this inequality to
a matroid $M$, it suffices to find a matrix whose ranks dominate those of
$M$ and agree on $A_1,\ldots,A_d$. The number of terms on the left can be
arbitrarily large. The first main result determines how many ranks on the
right can always be prescribed.

\begin{theorem}[Four-set interpolation]\label{thm:four}
Let $M$ be a matroid of rank $r$ on an $n$-element set $E$. For any four subsets
$A_1,\ldots,A_4$ of $E$, possibly repeated, and any infinite field $K$,
there exists a $K$-representable matroid $N$ of rank $r$ on $E$ such that
\begin{equation}\label{eq:four}
 r_N(X)\ge r_M(X)\quad(X\subseteq E),\qquad
 r_N(A_i)=r_M(A_i)\quad(1\le i\le4).
\end{equation}
For $n\ge1$ the conclusion also holds over every finite field with
$|K|>\binom{n-1}{\lfloor(n-1)/2\rfloor}$. There are five subsets of an
eight-element matroid for which simultaneous interpolation fails over
every field.
\end{theorem}

The domination condition preserves all independent sets of $M$. In the
terminology of weak maps, the identity gives a rank-preserving weak map
from $N$ to $M$ \cite{chooxley}. The choice of $N$ may depend on the
four sets. How small can a fixed family of matrices be if it must
accommodate every choice of $d$ sets?

Call a matrix rank $h$ a \emph{witness} for $M$ if $h(E)=r_M(E)$ and
$h\ge r_M$ pointwise. A witness passes a list of sets if it is exact on
every set in the list. A family covers the list if one of its
members passes it. The minimum size of a family covering all lists of
length at most $d$ is the \emph{width} $w_d$. Its fractional version $w_d^*$ allows nonnegative weights
and requires total weight at least one on the representations matching each
test. Write $\delta$ for the smallest number of subset ranks that cannot
be matched simultaneously. All three quantities are defined for general
finite languages in Sections~\ref{sec:finite} and~\ref{sec:depth}.

\begin{theorem}[Width at fixed depth]\label{thm:powers}
Over any fixed infinite field, let $M_t=\Va^{\oplus t}$ be the direct
sum of $t\ge1$ copies of the V\'amos matroid. Allow all witnesses
over that field with total rank $4t$, without fixing the ranks of the
summands. Then
\[
 \delta(M_t)=5,\qquad
 w_1^*(M_t)=(5/4)^t,\qquad w_2^*(M_t)=(5/3)^t .
\]
For $d=1,2$ the integral widths satisfy
$\displaystyle\lim_{t\to\infty}w_d(M_t)^{1/t}=5/(5-d)$.
\end{theorem}

A direct sum of witnesses gives upper bounds immediately. A general
dominating representation can increase the ranks of individual summands,
so the reverse bounds need a separate argument. In each summand we sample two sets
for which a single basis meets each set in a basis of its restriction. Contracting that basis
preserves both equalities on the remaining summands. A weighted graph on
five vertices gives the precise loss at each contraction. Two matrices
already suffice to recover the independent sets of every $M_t$ by
intersection, as shown in Section~\ref{sec:comparison}. Requiring the pointwise minimum of
the ranks to recover the whole rank function costs exponentially many
witnesses.

\subsection{Related work and the scope of the results}
An implication with at most one positive conclusion is a Horn clause.
The intersection characterization of Horn models is classical
\cite{dechter}. Khardon and Roth \cite[Section~8]{khar}
give a polynomial-size basis for $k$-quasi-Horn formulas for fixed $k$,
where each clause has at most $k$ positive literals.
Proposition~\ref{prop:local} expresses the criterion in terms of witnesses
for a single target. We use standard integral and fractional covers
\cite{lovasz} to quantify how many witnesses suffice. The language stays
fixed, since a new predicate can change which information counts as one test.

Nelson and van der Pol \cite[Lemma~2.2]{nelson} prove real representability
for matroids with at most four nonbases of size equal to the rank. In
the proof of their Claim~3.1.1 they relax unselected circuit-hyperplanes
of a sparse paving matroid. We adapt their minimal-counterexample
argument to four arbitrary subsets of an arbitrary matroid. Even one
prescribed subset can force many nonbases. In rank four, for example,
requiring a six-element set to have rank two forces all fifteen of its
four-subsets to be nonbases.

The reduced constraints have the hypergraph form used by B\'erczi
et al.\ \cite{split} to describe elementary split matroids. The extra
step needed here is to represent the allowed bases over the prescribed
field. We do so by constructing six subspaces that work simultaneously
for all feasible basis counts. Sharpness follows from the classical
V\'amos example and Ingleton's inequality \cite{ingleton,oxley,nelson}.

Pendavingh and van der Pol \cite{pendavingh} cover nonbases by flats
and also study a fractional relaxation. Our witnesses are entire
representable rank functions, and tests can involve subsets of any size.
Section~\ref{sec:comparison} compares the two quantities on the same
sequence of matroids.

Sections~\ref{sec:finite}--\ref{sec:composition} develop the transfer
parameters and their composition laws. Sections~\ref{sec:rank}
and~\ref{sec:two} identify the rank language and its first two closures.
Sections~\ref{sec:four} and~\ref{sec:vamos} prove
Theorem~\ref{thm:four}. Section~\ref{sec:sum} proves
Theorem~\ref{thm:powers}.

\section{Finite languages and local witnesses}\label{sec:finite}
Let $P$ be a finite set of predicates. Identify each object with the
subset of $P$ true of it. Let $\src\subseteq 2^P$ be a source family and
$Y\subseteq P$ a target. For $d\ge1$, consider all implications
\begin{equation}\label{eq:imp}
 \bigwedge_{p\in A}p\ \Longrightarrow\ \bigvee_{p\in B}p,
 \qquad A,B\subseteq P,\quad |B|\le d ,
\end{equation}
that hold throughout $\src$. The empty conjunction is true and the empty
disjunction false. Write $\Cl_d(\src)$ for the family of truth sets
satisfying these implications. The map $\src\mapsto\Cl_d(\src)$ is extensive and monotone.
It is idempotent because passing to its models leaves the valid
implications of the given form unchanged. Increasing $d$ can only shrink
this family.

Set $F=P\setminus Y$. A \emph{witness} is an $S\in\src$ containing $Y$.
A \emph{test} is a subset $B\subseteq F$. A witness passes $B$ if
$S\cap B=\varnothing$. Thus every witness preserves all positive
information, and a test specifies the negative information that it must
also preserve.

\begin{proposition}[Local criterion]\label{prop:local}
We have $Y\in\Cl_d(\src)$ if and only if every test of size at most $d$
is passed by some witness.
\end{proposition}
\begin{proof}
If a source-valid implication \eqref{eq:imp} fails at $Y$, then $A\subseteq Y$ and $B\subseteq F$.
A witness passing $B$ would also falsify the implication. Conversely, if
no witness passes $B$, the implication with antecedent $Y$ and consequent
$B$ holds on $\src$ and fails at $Y$.
\end{proof}

The empty test is included. When it fails, the antecedent $Y$ alone is
inconsistent with the source. If every test of unrestricted size is
passed by some witness, taking $B=F$ shows that $Y$ itself occurs in
$\src$. At bounded order the witness is allowed to depend on $B$.

\section{Obstruction depth and covering width}\label{sec:depth}
\begin{definition}\label{def:profile}
The \emph{obstruction depth} $\delta(Y\mid\src)$ is the least size of a
test passed by no witness, with value $\infty$ if there is no such test.
The \emph{covering width} $w_d(Y\mid\src)$ is the least number of
witnesses that together pass all tests in
$\cT_d=\{B\subseteq F:|B|\le d\}$. If no cover exists, the width is
$\infty$. We omit the source when it is clear.
\end{definition}

In particular $\delta=0$ when there is no witness, and $\delta=\infty$
precisely for $Y\in\src$. Since $\cT_d$ is finite, Proposition~\ref{prop:local}
gives
\begin{equation}\label{eq:depth}
 Y\in\Cl_d(\src)\quad\Longleftrightarrow\quad
 d<\delta(Y\mid\src)\quad\Longleftrightarrow\quad w_d(Y\mid\src)<\infty .
\end{equation}
At order one, $w_1$ is the minimum size of a nonempty family of source
sets whose intersection is $Y$. Indeed, each predicate outside $Y$ must
be missing from some member, and all predicates in $Y$ must be common
to every member.

For each witness put $D_S=S\setminus Y$ and $O_S=F\setminus D_S$.
The feasible tests form the downward-closed family
$\bigcup_S2^{O_S}$. A test fails exactly when it meets every $D_S$.
Thus $\delta$ is the transversal number of the family of excess sets
$\{D_S\}$, while $w_d$ is the minimum number of the sets $2^{O_S}$
needed to cover $\cT_d$. The two parameters measure distinct features of
the same family. The empty family has transversal number zero.
A family containing the empty set has no transversal and is assigned
transversal number $\infty$.

\subsection{Fractional covers and lower bounds}
The \emph{fractional covering width} is the optimum
\begin{equation}\label{eq:lp}
 w_d^*=\min\left\{\sum_S x_S:
 x_S\ge0,\quad \sum_{S:\,S\cap B=\varnothing}x_S\ge1
 \ \text{for all }B\in\cT_d\right\},
\end{equation}
where variables run over witnesses. An infeasible program has value
$\infty$. The empty test forces $w_d^*\ge1$.

\begin{lemma}[Averaging and rounding]\label{lem:round}
If a random test in $\cT_d$ is passed by any fixed witness with
probability at most $p>0$, then $w_d^*\ge1/p$. If $w_d^*$ is finite
and $u=|\cT_d|$, then
\[
 w_d^*\le w_d\le \left\lceil w_d^*(1+\log u)\right\rceil ,
\]
where $\log$ is the natural logarithm.
\end{lemma}
\begin{proof}
Average the constraints in \eqref{eq:lp} over the test distribution.
This gives $1\le p\sum_S x_S$. For the upper bound, normalize optimal
weights to probabilities and draw $m=\lceil w_d^*(1+\log u)\rceil$
independent witnesses. The probability of missing any particular test
is at most $\exp(-m/w_d^*)$. Summing over all tests gives at most
$e^{-1}<1$. Integral covers give feasible fractional covers.
\end{proof}

\begin{proposition}[Cost of a minimum obstruction]\label{prop:min}
If $\delta=m<\infty$ and $1\le d<m$, then
\[
 w_d\ge d+1,\qquad w_d^*\ge\frac{m}{m-d}.
\]
Both bounds are equalities if a minimum obstruction $H$ has, for every
$h\in H$, a witness with excess set exactly $\{h\}$.
\end{proposition}
\begin{proof}
Every witness has an excess predicate because $\delta$ is finite.
For any family of at most $d$ witnesses, choose one such predicate
from each. The chosen predicates form a test missed by that family. For the fractional bound choose
a uniform $d$-subset of $H$. Every witness has some excess in $H$, so
its probability of passing is at most $(m-d)/m$. Apply
Lemma~\ref{lem:round}. Under the stated condition any $d+1$ of the
designated witnesses suffice, and assigning weight $1/(m-d)$ to each
of the $m$ witnesses covers every test.
\end{proof}

\begin{example}\label{ex:three}
Let $P=\{p,q,s\}$, $Y=\varnothing$ and
$\src=\{\{p\},\{q\},\{s\}\}$. Every pair can be omitted by one
source set, but none omits all three. Thus $\delta=3$. Two witnesses
cover all singletons, and all three are needed to cover the pairs.
Assigning weight $1/2$ to each gives $w_1^*=3/2$, which is optimal by
Proposition~\ref{prop:min}. In Section~\ref{sec:vamos} the same argument
will apply to five distinguished predicates in a rank language.
\end{example}

\section{Composition of transfers}\label{sec:composition}
For nonempty families $\cA,\cB$ in one language put
\[
 W_d(\cA,\cB)=\max_{Y\in\cB} w_d(Y\mid\cA),\qquad
 W_d^*(\cA,\cB)=\max_{Y\in\cB} w_d^*(Y\mid\cA).
\]
There are two different ways to combine covers. One replaces an
intermediate witness by witnesses from another source. The other joins
witnesses on disjoint predicate sets.

\begin{theorem}[Successive transfers]\label{thm:comp}
For nonempty families $\cA,\cB,\src\subseteq 2^P$,
\[
 \begin{aligned}
 W_d(\cA,\src)&\le W_d(\cA,\cB) W_d(\cB,\src),\\
 W_d^*(\cA,\src)&\le W_d^*(\cA,\cB) W_d^*(\cB,\src).
 \end{aligned}
\]
Both bounds can be attained at order one with arbitrarily large factors.
\end{theorem}
\begin{proof}
It suffices to consider finite right-hand sides. Fix $Y\in\src$ and
cover its tests by intermediate witnesses $S\in\cB$. Replace each $S$ by
a cover of its tests from $\cA$. If $S$ passes $B$, then $B$ is a test for
$S$ and some replacement passes it. Every replacement contains $Y$.
For fractional covers assign each replacement the product of the two
weights, adding contributions for repeated witnesses. The total weight
passing $B$ is at least the weight of intermediate witnesses passing $B$.

For equality let $P=[a]\times[b]$, where $[a]=\{1,\ldots,a\}$. Take
$\cA$ to be the complements of singletons, $\cB$ the complements of rows
and $\src=\{\varnothing\}$. Covering the missing predicates in a row
requires all $b$ of its singleton omissions. Covering the grid requires
all $a$ rows or all $ab$ singletons. These requirements also force unit
weight on each of the necessary witnesses in the fractional programs.
\end{proof}

\begin{proposition}[Independent languages]\label{prop:product}
For pairwise disjoint finite $P_i$, take targets $Y_i\subseteq P_i$ and
source families $\src_i\subseteq 2^{P_i}$, $1\le i\le t$. Set
$Y=\bigcup_i Y_i$ and $\src=\{\bigcup_i S_i:S_i\in\src_i\}$.
Then $\delta(Y\mid\src)=\min_i\delta(Y_i\mid\src_i)$ and
\[
 w_d(Y\mid\src)\le\prod_i w_d(Y_i\mid\src_i),\qquad
 w_d^*(Y\mid\src)\le\prod_i w_d^*(Y_i\mid\src_i).
\]
\end{proposition}
\begin{proof}
A test has a witness precisely when each restriction to $P_i$
has a local witness. A failed local test also fails globally.
Take all products of the local covers, multiplying weights in the
fractional case. Each restriction of a test of size at most $d$ still has
size at most $d$, so the product gives the asserted bounds.
\end{proof}

A subset of a direct sum of matroids can meet every summand. Its rank
is one observation involving all those summands. Moreover, a matrix
dominating the direct sum need not split into blocks. Both features enter
the proof of Theorem~\ref{thm:powers}.

\section{The language of lower rank bounds}\label{sec:rank}
Fix $|E|=n$, $0\le r\le n$, and a field $K$. The target universe consists
of functions $f:2^E\to\{0,\ldots,r\}$ with $f(E)=r$. Use the predicates
\[
 p_{X,j}:\quad f(X)\ge j,\qquad X\subseteq E,\quad 1\le j\le r .
\]
Identify $f$ with $Y_f=\{p_{X,j}:j\le f(X)\}$, using only the
indices above. In this language $\Cl_d$ denotes the closure restricted
to truth sets of the form $Y_f$. Write
$\lin_r(K)$ for ranks of matrices over $K$ with columns indexed by $E$
and total rank $r$. Write $\inc_r$ for the functions with $f(\varnothing)=0$
and
\begin{equation}\label{eq:inc}
 0\le f(Y)-f(X)\le |Y\setminus X|\qquad(X\subseteq Y).
\end{equation}
The family $\mat_r$ of matroid ranks consists of the submodular members
of $\inc_r$. We use the standard rank axioms, basis extension, duality
and minors of matroids \cite{oxley}.

\begin{lemma}[Rank tests]\label{lem:tests}
With source $\lin_r(K)$, a witness for $f$ is a rank $h\in\lin_r(K)$ with $h\ge f$ pointwise.
For the purposes of computing $\delta,w_d,w_d^*$, one may take a test
of size at most $d$ to be a list of at most $d$ subsets of $E$ and require
$h(X)=f(X)$ on each listed subset. For $f=r_M$, domination is equivalent
to independence of every basis of $M$ in the witness.
\end{lemma}
\begin{proof}
Inclusion of truth sets is pointwise domination. If $f(X)<r$, the
strongest absent threshold to keep false is $p_{X,f(X)+1}$. Doing so
forces equality and keeps every other absent threshold at $X$ false.
When $f(X)=r$, equality is automatic. Thus each predicate test is
implied by an equality test of at most the same size, and every equality
test has an equivalent predicate test with automatic equalities removed.
Thus the two covering programs have the same feasible weights.
Applying the comparison at each order also preserves the least
size of a failed test, including the empty test.
Finally, every independent set of $M$ extends to a basis, and $r_M(X)$
is the maximum size of an independent subset of $X$.
\end{proof}

Two reductions will be useful. First, duality replaces $r_M(X)$ by
\[
 r_{M^*}(X)=|X|-r+r_M(E\setminus X).
\]
In particular $r_{N^*}(X)-r_{M^*}(X)=r_N(E\setminus X)-r_M(E\setminus X)$
when $r_N(E)=r_M(E)$. Hence domination is preserved, and exactness on
$A$ becomes exactness on $E\setminus A$. Orthogonal complementation of
the row space preserves representability over the same field. These
operations are reversible.

Second, a \emph{cyclic flat} is a flat whose restriction has no coloops.
A coloop belongs to every basis. The following observation uses the
determination of a matroid by its cyclic flats and their ranks
\cite{bonin}.

\begin{proposition}[Reduction to cyclic flats]\label{prop:cyclic}
For a matroid target, restricting the equality tests to cyclic flats
does not change $\delta,w_d$ or $w_d^*$.
\end{proposition}
\begin{proof}
For $X\subseteq E$, let $L$ be its closure in $M$ and let $Z$ be obtained
by removing all coloops of $M|L$ from $L$. Each removed element belongs
to $X$, since $X$ spans $L$. The remaining set $Z$ is a flat, since its
closure lies in $L$ and contains no removed coloop. Every element of $Z$
lies on a circuit in $L$, necessarily contained in $Z$. Thus $Z$ is
cyclic and $r_M(X)=r_M(Z)+|X\setminus Z|$. Any dominating matroid rank exact
on $Z$ satisfies
\[
 r_M(X)\le h(X)\le h(Z)+|X\setminus Z|=r_M(X).
\]
Replace each requested set by its cyclic flat. This makes the test at
least as strong without increasing its size. The reverse comparison
follows since cyclic flats are among all subsets.
\end{proof}

\section{The first two closures}\label{sec:two}
Throughout Sections~\ref{sec:two}--\ref{sec:four}, assume that $K$ is
infinite or satisfies the field-size bound of Theorem~\ref{thm:four}.
The bound is sufficient. Some restriction on finite fields is necessary.
For instance, the uniform rank-two matroid $U_{2,4}$ has no rank-two
dominator over $\mathbb F_2$. Preserving every pair would require four
distinct lines in $\mathbb F_2^2$, which has only three.
The cases of an empty ground set, rank zero and full rank in the
matroid interpolation statements are immediate.

\subsection{Two linear algebra facts}
A nonzero polynomial over $K$ has a nonzero specialization in $K$ if
its degree in each variable is less than $|K|$ in the finite case.
Indeed, induct on the number of variables, specializing a nonzero
coefficient first and using the univariate root bound. In a matrix with $s$ rows and $n$ columns, suppose each column is
linear in its own parameters. A parameter occurs in only one column,
so the product of any set of nonzero $s\times s$ minors has individual
degrees at most $\binom{n-1}{s-1}$ for $1\le s\le n$. Indeed, each
minor has degree at most one in that parameter, and only minors using
its column contribute. The maximum over $s$ is the field-size bound
in Theorem~\ref{thm:four}.

We record the vector-space form of Rado's theorem \cite{rado}.
\begin{lemma}[Independent representatives]\label{lem:rado}
Subspaces $U_1,\ldots,U_m$ admit linearly independent vectors
$v_i\in U_i$ if and only if
$\dim\sum_{i\in I}U_i\ge |I|$ for every $I\subseteq[m]$.
\end{lemma}
\begin{proof}
Necessity is immediate. Induct on $m$, the cases $m=0,1$ being clear.
If equality holds for some nonempty proper $I$, choose representatives
there by induction. They span $\sum_{i\in I}U_i$. In the quotient by
this span, the conditions on the remaining subspaces follow by applying
the original conditions to $I\cup J$ for each remaining index set $J$.
Lift independent representatives from the quotient. Otherwise choose a
nonzero vector of $U_m$ and quotient by its line. Each nonempty set of
remaining indices had a surplus of at least one dimension, so induction
applies again.
\end{proof}

\subsection{One prescribed set}
\begin{theorem}\label{thm:one}
For $f\in\inc_r$ and $A\subseteq E$, the rank
\[
 R_A(X)=\min\{r,|X|,f(A)+|X\setminus A|\}
\]
belongs to $\lin_r(K)$, dominates $f$ and agrees with $f$ on $A$.
Consequently $f=\min_{A\subseteq E}R_A$ and
$\Cl_1(\lin_r(K))=\inc_r$.
\end{theorem}
\begin{proof}
Put $a=f(A)$. Constrain the columns indexed by $A$ to a fixed
$a$-dimensional subspace of $K^r$ and leave all other columns free.
Every $r$-set with at most $a$ members in $A$ has a nonzero determinant
polynomial, as seen by assigning distinct coordinate vectors in a basis
adapted to the subspace. For $r>0$ choose all these determinants nonzero
simultaneously. The inequality $a+|E\setminus A|\ge r$ follows from
\eqref{eq:inc}, so every set of size at most $r$ with at most $a$
members in $A$ extends to such an $r$-set. The maximum size of such a
subset of $X$ is $R_A(X)$, and the subspace restriction gives the
matching upper bound. For $r=0$ the zero map suffices.

Equation~\eqref{eq:inc} gives $f(X)\le f(X\cap A)+|X\setminus A|$
and $f(X)\le |X|$, proving domination and equality at $A$. Conversely,
a member of the first closure is the pointwise minimum of a nonempty
family of linear ranks by Lemma~\ref{lem:tests}. Normalization,
monotonicity and the upper increment bound all pass to that minimum.
For the last assertion take a rank attaining the minimum at the smaller
of two nested sets and apply its increment bound.
\end{proof}

\subsection{Two prescribed sets}
\begin{theorem}\label{thm:two}
For a matroid $M$ with $r_M\in\mat_r$ and $A,B\subseteq E$, a single rank in $\lin_r(K)$
dominates $r_M$ and is exact on $A,B$. In particular
$\Cl_2(\lin_r(K))=\mat_r$.
\end{theorem}
\begin{proof}
Write $\nu(X)=|X|-r_M(X)$ and let $k=n-r$, $a=\nu(A)$, $b=\nu(B)$,
$c=\nu(A\cap B)$. Nullity is nondecreasing and supermodular, so
$c\le\min(a,b)$ and $a+b-c\le\nu(A\cup B)\le k$.
For $X\subseteq E$ let $K^X$ denote its coordinate space inside $K^E$.
Seek a kernel spanned by $k$ vectors with the following restrictions.
\[
\begin{array}{c|cccc}
 \text{allowed space}&K^{A\cap B}&K^A&K^B&K^E\\ \hline
 \text{number of vectors}&c&a-c&b-c&k-a-b+c
\end{array}
\]
Fix a basis $T$ of $M$ and project by $\pi:K^E\to K^E/K^T$. Since
$X\cap T$ is independent, $|X\cap T|\le r_M(X)$ and hence
$\dim\pi(K^X)=|X\setminus T|\ge\nu(X)$. The four spaces for
$A\cap B,A,B,A\cup B$ therefore have projected dimensions at least
$c,a,b,a+b-c$, respectively. These bounds cover every subfamily avoiding
the unrestricted vectors, according as it uses neither, one or both
of the middle two groups. Any subfamily using an unrestricted vector
has the whole $k$-dimensional quotient available.

Lemma~\ref{lem:rado} gives an independent choice in this quotient.
Thus the determinant on the $k$ coordinates outside $T$ is a nonzero
polynomial in the allowed entries. Use the $k$ vectors as rows. Each
entry occurs in at most $\binom{n-1}{k-1}$ of the determinants as $T$
varies, so when $k>0$ one choice works for all bases. When $k=0$ use
the zero kernel. The row span $L$ of the chosen vectors projects isomorphically onto
$K^E/K^T$ for every basis $T$. Thus $L\cap K^T=0$ and the images of
the coordinate vectors in $K^E/L$ preserve every basis. The kernel meets $K^A$ and $K^B$ in dimensions at least
$a$ and $b$, respectively, forcing equality of both ranks by domination.

Conversely let $f$ belong to the second closure. It lies in $\inc_r$ by
Theorem~\ref{thm:one}. For each $A,B$, take a dominating linear rank
$h$ exact on both. Then
\[
 f(A)+f(B)=h(A)+h(B)\ge h(A\cup B)+h(A\cap B)
 \ge f(A\cup B)+f(A\cap B).
\]
Thus $f$ is submodular.
\end{proof}

\section{Interpolation on four arbitrary subsets}\label{sec:four}
We prove the existence assertion of Theorem~\ref{thm:four}. The
minimality argument in \cite[Lemma~2.2]{nelson} reduces an obstruction
with four nonbases to elements in exactly two of them. Here the sets
can have arbitrary nullities. We must lift the representation through
contraction while keeping an exceptional set exact and preserving
every target basis. After this reduction, submodularity in the dual
supplies the numerical bounds for a construction on the edges of $K_4$.

\subsection{Reduction to six independent classes}

\begin{lemma}[Reduction of membership patterns]\label{lem:reduce}
Fix $K$ and take a smallest counterexample to \eqref{eq:four}
among the ground-set sizes allowed by Theorem~\ref{thm:four}.
Every element belongs to exactly two of the four indexed sets. Each class
$E_{ij}=\{e\in E:\{a:e\in A_a\}=\{i,j\}\}$, for $1\le i<j\le4$,
is independent in both $M$ and $M^*$. Empty classes are allowed.
\end{lemma}
\begin{proof}
There is no counterexample on the empty ground set. The required field size is
nondecreasing in $n$, so all smaller instances over the same field have witnesses.
Simultaneous complementation of the tests and dualization of the matroid preserve
counterexamples, by the dual rank formula in Section~\ref{sec:rank}.

Suppose first that $e$ lies in at least three tests. If $e$ is a loop, delete it and
restore a zero column. Otherwise there is at most one test $D$ avoiding it. If such
a $D$ spans $e$ in $M$, enlarge $D$ to $D\cup\{e\}$. Its rank does not change, and
equality on the enlarged set forces equality on $D$ under domination. Thus either
all four designated sets now contain $e$, or there is one remaining
set avoiding $e$ and it does not span $e$. In what follows $D$ denotes
only this remaining set, if present.

Apply minimality to $M/e$ on the tests with $e$ removed. Lift the columns $v_x$ of a
witness for $M/e$ to $(v_x,z_x)$ and set $v_e'=(0,1)$. Set $z_x=0$ on $D$ when it
exists and leave all other $z_x$ free. Every test containing $e$ has the required
rank by projection, since the new column contributes one dimension and
$r_M(A_i)=1+r_{M/e}(A_i\setminus\{e\})$ for $e\in A_i$. If $D$ exists, the zero last coordinates keep its rank equal to
$r_{M/e}(D)=r_M(D)$, since $e$ is outside its closure. A basis containing $e$ is
preserved automatically. If a basis $B$ avoids $e$, then
$r_{M/e}(B)=r_M(B\cup\{e\})-1=r-1$. Thus the projected columns of $B$
have rank $r-1$ by domination and the total rank of the witness. If $D$ exists, their unique linear relation up
to scale cannot be supported on $B\cap D$. Indeed $B\cap D$ remains independent in
$M/e$, since $e$ is outside the closure of $D$. When $D$ is absent there is no
restriction on the last row. In either case some free $z_x$ has nonzero
coefficient in the equation $\sum_{x\in B}\lambda_xz_x=0$ for the
projected relation $(\lambda_x)_{x\in B}$. Avoiding this equation keeps
$B$ independent, so its determinant is a nonzero linear polynomial. A simultaneous nonzero choice exists. Indeed,
each free coordinate occurs in at most $\binom{n-1}{r-1}$ basis determinants, so the
product has individual degrees below $|K|$ in the finite case. The specialization
argument of Section~\ref{sec:two} applies. This excludes incidence at least three.
Applying the same argument in the dual excludes incidence at most one.

Finally, if $E_{ij}$ is dependent, take $e$ in a circuit of that class. Delete $e$
and use minimality. The total rank is unchanged. Restore $e$ as a variable linear
combination of the columns of $E_{ij}\setminus\{e\}$. Deleting the circuit element
did not lower either incident test rank. Restoration in the indicated span keeps
those ranks fixed and leaves all other tests unaffected. For every basis $B$
containing $e$, some $x\in E_{ij}\setminus\{e\}$ replaces $e$ in $B$. Otherwise
$B\setminus\{e\}$ spans the whole class, including $e$. Specializing the new column to $x$ shows
the corresponding determinant polynomial is nonzero. The same individual degree
bound works, also when the combination is identically zero for a loop. This proves
independence in $M$. In the dual the complementary tests permute the six classes by
opposite edges, proving the other independence assertion.
\end{proof}

\subsection{A four-vertex dimension construction}

Write $V_0=[4]$ and let $\edgeall=\binom{V_0}{2}$. We use $ij$ for an edge, $S_i$
for the star at $i$, and $T_i=\edgeall\setminus S_i$ for the opposite triangle. For
nonnegative integer edge counts $y=(y_{ij})$ put $y(F)=\sum_{e\in F}y_e$. Each star
collects the classes in one prescribed set. Its opposite triangle
collects the classes in the complement, where the dual rank must be
kept fixed. Figure~\ref{fig:star} illustrates this correspondence.

\begin{figure}[H]
\centering
\begin{minipage}[c]{.41\linewidth}
\centering\small
\setlength{\unitlength}{.95pt}
\begin{picture}(164,120)(-22,-8)
\thinlines
\put(0,4){\line(1,0){120}}
\put(0,4){\line(3,5){60}}
\put(120,4){\line(-3,5){60}}
\thicklines
\put(0,4){\line(2,1){60}}
\put(120,4){\line(-2,1){60}}
\put(60,34){\line(0,1){70}}
\put(0,4){\circle*{4}}\put(120,4){\circle*{4}}
\put(60,34){\circle*{4}}\put(60,104){\circle*{4}}
\put(60,24){\makebox(0,0){$1$}}\put(60,112){\makebox(0,0){$2$}}
\put(-8,4){\makebox(0,0){$3$}}\put(128,4){\makebox(0,0){$4$}}
\put(71,64){\makebox(0,0){$E_{12}$}}
\put(34,33){\makebox(0,0){$E_{13}$}}\put(86,33){\makebox(0,0){$E_{14}$}}
\put(16,56){\makebox(0,0){$E_{23}$}}\put(104,56){\makebox(0,0){$E_{24}$}}
\put(60,-4){\makebox(0,0){$E_{34}$}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[c]{.55\linewidth}
\small
For the first test the three edges incident with vertex $1$ give
\[
 A_1=E_{12}\cup E_{13}\cup E_{14}.
\]
The outer triangle gives its complement
\[
 E\setminus A_1=E_{23}\cup E_{24}\cup E_{34}.
\]
If the nullity of $A_1$ is $d_1$, a dual basis of size $k$ must
take at least $d_1$ elements from the star.
\end{minipage}
\caption{Membership classes after the reduction in Lemma~\ref{lem:reduce}.}
\label{fig:star}
\end{figure}

\begin{lemma}[Four stars]\label{lem:stars}
Let $k,d_1,\ldots,d_4$ be nonnegative integers and set $t=\sum_i d_i-k$. Suppose
\begin{equation}\label{eq:params}
 \sum_{i=1}^4(t-d_i)_+\le \max(t,0),\qquad (x)_+=\max(x,0).
\end{equation}
Over any field there are subspaces $U_{ij}$ of a $k$-dimensional space, depending
only on $k$ and the four $d_i$, with
\begin{equation}\label{eq:tri}
 \dim\sum_{e\in T_i}U_e\le k-d_i .
\end{equation}
For \emph{every} nonnegative integer vector $y$ satisfying
\begin{equation}\label{eq:feas}
 y(\edgeall)=k,\qquad y(S_i)\ge d_i,\qquad y_{ij}\le d_i+d_j-t ,
\end{equation}
these spaces satisfy all the inequalities
\begin{equation}\label{eq:rado}
 y(F)\le \dim\sum_{e\in F} U_e\qquad(F\subseteq\edgeall).
\end{equation}
\end{lemma}

\begin{proof}
The star constraints give an upper bound $y(T_i)\le k-d_i$.
Our goal is to attain this capacity on each triangle while allowing
every feasible $y$ on all edge sets simultaneously.
Use direct sums of the following elementary systems. A free dimension is available
on every edge. A dimension at vertex $i$ is available precisely on $S_i$. A graphic
system on $J\subseteq V_0$ with $|J|\ge2$ has ambient dimension $|J|-1$ and assigns
the line $K(e_i-e_j)$ to $ij\subseteq J$, zero to all other edges, in the
coordinate-sum-zero space on $J$. On an edge set its dimension contribution is the
number of vertices of $J$ minus the number of components of the induced graph on
$J$, counting isolated vertices. A spanning forest proves the formula in every
characteristic. In each direct sum, $U_e$ is the sum of the spaces available to $e$.

\emph{Case 1.} If $t\le0$, use $-t$ free dimensions and $d_i$ dimensions at each
vertex $i$. For nonempty $F$ with incident vertex set $J$, the resulting dimension
is $\sum_{i\in J}d_i-t$. On two vertices this is the edge bound in \eqref{eq:feas},
on three it is $k-d_i$ for the missing vertex $i$, and on four it is $k$.
In the three-vertex case $F\subseteq T_i$ gives
$y(F)\le y(T_i)=k-y(S_i)\le k-d_i$. This proves \eqref{eq:rado}
in each case, and \eqref{eq:tri} holds with equality.

\emph{Case 2.} Suppose $t>0$. Put
\[
 p_i=(t-d_i)_+,\qquad c_i=(d_i-t)_+,\qquad P=\sum_i p_i .
\]
By \eqref{eq:params} we have $P\le t$. Take $t-P$ graphic systems on all four
vertices, $p_i$ graphic systems on $V_0\setminus\{i\}$ for each $i$, and $c_i$
dimensions at vertex $i$. The ambient dimension is
\[
 3(t-P)+2P+\sum_i c_i=3t-P+\sum_i c_i=k,
\]
since $d_i=t-p_i+c_i$.

The empty edge set satisfies \eqref{eq:rado} trivially. For nonempty
$F$, write $G$ for its graph on the incident vertices $J$. Disconnected components
contribute additively to the dimension. If $G$ is connected with a cut vertex $i$
such that $p_i>0$, split the edges at $i$ into two nonempty parts meeting only at
$i$. Every graphic dimension is additive across this split, since no cycle crosses
it. The dimensions at vertices are also additive, since $c_i=0$. It therefore
suffices, by induction on the edge count, to consider a connected $G$ with no such
cut vertex.

In that case the full graphic contribution per copy is $|J|-1$. The system omitting
$i$ contributes $|J|-1-\mathbf 1_{i\in J}$ whenever $p_i>0$. Indeed, deleting an
incident $i$ leaves a connected graph on the other incident vertices, possibly a
single vertex. Hence the dimension is
\begin{equation}\label{eq:dim}
 t(|J|-1)-\sum_{i\in J}p_i+\sum_{i\in J}c_i=\sum_{i\in J}d_i-t .
\end{equation}
This proves \eqref{eq:tri} on each full triangle. For two, three or four incident
vertices, the same three bounds as in Case 1 prove \eqref{eq:rado}. Additivity
recovers every split and every component.

\end{proof}

\subsection{From triangle capacities to a representation}

\begin{proposition}[All bases allowed by the reduced tests]\label{prop:allbases}
Assume the partition and independence properties of Lemma~\ref{lem:reduce}.
After dualizing and complementing the sets if necessary, write $M$ for
the resulting rank-$r$ matroid, with corank $k\le n/2$. There is a
witness whose bases are precisely the $r$-sets $B$ with
$|B\cap A_i|\le r_M(A_i)$ for $1\le i\le4$.
\end{proposition}
\begin{proof}
Write $m_{ij}=|E_{ij}|$. Identify each star $S_i$ with its union of classes $A_i$
and $T_i$ with $E\setminus A_i$. Put
\[
 d_i=|A_i|-r_M(A_i),\qquad
 r_{M^*}(T_i)=k-d_i,\qquad
 t=\sum_i d_i-k .
\]
For $\{i,j,h,\ell\}=[4]$, the union $T_h\cup T_\ell=E\setminus E_{h\ell}$ spans
$M^*$ because $E_{h\ell}$ is independent in $M$. Their intersection $E_{ij}$ is
independent in $M^*$. Submodularity in $M^*$ gives
\begin{equation}\label{eq:edgecap}
 m_{ij}\le(k-d_h)+(k-d_\ell)-k=d_i+d_j-t.
\end{equation}
Summing over six pairs yields $2k\le n\le 3\sum_i d_i-6t=3(k-t)$, hence $3t\le k$.
To check \eqref{eq:params}, we may assume $t>0$. For $I=\{i:d_i<t\}$ the desired
inequality reads $\sum_{i\in I}d_i\ge (|I|-1)t$. It is immediate for $|I|\le1$,
follows from \eqref{eq:edgecap} for $|I|=2$, and follows from $3t\le k$ and $\sum_i
d_i=k+t$ for $|I|=4$. It remains to treat $I=[4]\setminus\{\ell\}$. Write
$S=\sum_{i\in I} d_i$. The opposite triangle must contain enough elements to attain
its target rank. Applying \eqref{eq:edgecap} to its three edges gives
\begin{equation}\label{eq:trianglecount}
 S-t=k-d_\ell=r_{M^*}(T_\ell)\le |T_\ell|
 \le \sum_{ij\in\binom I2}(d_i+d_j-t)=2S-3t.
\end{equation}
Thus $S\ge2t$, exactly the missing inequality. This proves \eqref{eq:params}.

For an allowed $r$-set $B$ take $Y=E\setminus B$ and
$y_{ij}=|Y\cap E_{ij}|$. The identities
\[
 y(\edgeall)=k,\qquad
 y(S_i)=|A_i|-|B\cap A_i|\ge d_i,\qquad y_{ij}\le m_{ij}
\]
and \eqref{eq:edgecap} give \eqref{eq:feas}. Use the subspaces of Lemma~\ref{lem:stars}. Assign to each
element of $E_{ij}$ a variable vector in $U_{ij}$. For $Z\subseteq Y$, let $F$
consist of the edges whose classes meet $Z$. Then $|Z|\le y(F)\le\dim\sum_{e\in F}
U_e$ by \eqref{eq:rado}. Lemma~\ref{lem:rado} therefore gives a nonzero determinant
polynomial for $Y$. Every basis of $M$ obeys the four bounds, so the
allowed $Y$ include every basis of $M^*$. Take the product of the
corresponding determinants for all allowed $Y$. Each scalar parameter occurs with degree at most $\binom{n-1}{k-1}$, since it
occurs in only one column. Thus a single specialization preserves all these
determinants. For $k=0$ the empty matrix suffices.

The resulting rank-$k$ representation dominates $M^*$ because it
preserves every basis of $M^*$. On each $T_i$ its rank lies between
$r_{M^*}(T_i)=k-d_i$ and the upper bound $k-d_i$ in \eqref{eq:tri}. Conversely any basis of this representation meets every $T_i$ in at
most $k-d_i$ elements. Its complement satisfies all four original bounds. Dualizing
proves the proposition.
\end{proof}

\begin{proof}[Proof of the existence assertion in Theorem~\ref{thm:four}]
Take a counterexample of minimum ground-set size over the fixed field.
By Lemma~\ref{lem:reduce} it consists of six classes, each independent in
both the matroid and its dual. Complement the tests and dualize if needed
to achieve $k\le n/2$. This permutes the six classes by opposite edges.
Proposition~\ref{prop:allbases} now supplies a witness, a contradiction.
\end{proof}

\begin{corollary}[Closures and rank inequalities]\label{cor:closure}
Under the same field-size hypothesis,
\[
 \boxed{\Cl_4(\lin_r(K))=\Cl_3(\lin_r(K))=\Cl_2(\lin_r(K))=\mat_r.}
\]
If \eqref{eq:motivation} holds for all members of $\lin_r(K)$ with
$d\le4$ and $F$ coordinatewise nondecreasing, then it holds for all
members of $\mat_r$. There is no monotonicity assumption on $H$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:tests}, four-set interpolation places every matroid
rank in the fourth closure. The reverse inclusions follow from nesting
and Theorem~\ref{thm:two}. For the inequality, take a witness exact on
the sets on the right. Its left side is at least the target left side,
and the two right sides coincide.
\end{proof}

\begin{corollary}[Small descriptions by rank constraints]\label{cor:split}
Under the field hypothesis of Theorem~\ref{thm:four}, a matroid with at
most four cyclic flats other than $\varnothing$ and $E$ is representable
over $K$. The same holds if the bases are exactly the $r$-sets satisfying
at most four constraints $|B\cap H_i|\le a_i$.
\end{corollary}
\begin{proof}
In the first case interpolate the listed flats. Equality on the two
excluded sets is automatic, so Proposition~\ref{prop:cyclic} gives
equality everywhere. In the second case interpolate the $H_i$.
Every independent set extends to a basis, hence $r_M(H_i)\le a_i$.
Each witness basis $B$ satisfies
$|B\cap H_i|\le r_M(H_i)\le a_i$, so is a basis of $M$. The converse holds by domination.
\end{proof}

\paragraph{Connection with elementary split matroids.}
B\'erczi et al.\ \cite[Theorem~6]{split} give a hypergraph construction
with the basis constraints of Corollary~\ref{cor:split}. In fact, the
four sets in Proposition~\ref{prop:allbases} satisfy their two hypotheses
with $a_i=r_M(A_i)$. For $i\ne j$, $A_i\cap A_j=E_{ij}$ is independent
in $M$ and $A_i\cup A_j$ spans $M$ since its complement is independent
in $M^*$. Submodularity and the increment bound give
\[
 |A_i\cap A_j|\le a_i+a_j-r,\qquad
 a_i+|E\setminus A_i|\ge r .
\]
This explains why the reduced constraints define a matroid.
Proposition~\ref{prop:allbases} supplies a linear representation of
that matroid. The construction itself is independent of that characterization.

\paragraph{Finite check of Lemma~\ref{lem:stars}.}
The \LaTeX{} source includes a check for $1\le k\le15$ and
$0\le d_1\le\cdots\le d_4\le k$ subject to \eqref{eq:params} and
$d_i+d_j\ge t$ for distinct indices. It computes the graphic ranks both
by spanning forests and by spans of binary incidence vectors. It checks
the triangle bounds and enumerates every nonnegative six-tuple satisfying
\eqref{eq:feas}. The $5{,}629{,}755$ choices of parameters and counts in
Case~1 and $1{,}418{,}543$ in Case~2 give $451{,}091{,}072$ checks of
\eqref{eq:rado} across the $64$ edge subsets. The proof is independent
of this computation.

\section{The sharp obstruction on five sets}\label{sec:vamos}
Partition an eight-element set into pairs $A,B,C,D$, writing $AB$ for
$A\cup B$ and similarly for other unions. The V\'amos matroid $\Va$ has
rank four. Its bases are all four-subsets except
\begin{equation}\label{eq:letters}
 \cH=\{AB,AC,AD,BC,BD\}.
\end{equation}
Any two excluded sets intersect in at most two elements. Consequently,
when a basis exchange has at least two candidates, at most one is
excluded, and when it has only one, the result is the other basis.
This verifies basis exchange. Each triple extends to a basis and each
five-set contains a basis. Thus the five members of $\cH$ have rank
three, and every other subset $X$ has rank $\min(4,|X|)$.

\subsection{Why the fifth rank can fail}\label{sec:five}
Ingleton's inequality for four groups of columns with rank function $h$
is \cite{ingleton}
\begin{equation}\label{eq:ingleton}
 \begin{aligned}
 &h(A)+h(B)+h(CD)+h(ABC)+h(ABD)\\
 &\hspace{28mm}\le h(AB)+h(AC)+h(AD)+h(BC)+h(BD).
 \end{aligned}
\end{equation}
For completeness let $U_X$ denote the span of the columns in $X$ and
put $L=U_A\cap U_B$. The image of $L$ modulo $U_C$ lies in the
intersection of the images of $U_A$ and $U_B$. Hence
\[
 \dim L-\dim(L\cap U_C)
 \le h(AC)+h(BC)-h(ABC)-h(C).
\]
Add the analogous estimate for $D$ and use
\[
 \dim(L\cap U_C)+\dim(L\cap U_D)
 \le \dim L+\dim(U_C\cap U_D).
\]
Substituting $\dim L=h(A)+h(B)-h(AB)$ and
$\dim(U_C\cap U_D)=h(C)+h(D)-h(CD)$ gives
\eqref{eq:ingleton}.

\begin{proof}[Proof of sharpness in Theorem~\ref{thm:four}]
For $\Va$ the left side of \eqref{eq:ingleton} is $2+2+4+4+4=16$,
while its right side is $5\cdot3=15$. Under domination the left side
cannot decrease. Exactness on $\cH$ keeps the right side at $15$.
No linear witness can therefore be exact on all five sets, over any
field.
\end{proof}

This also proves sharpness for the inequality statement in
Corollary~\ref{cor:closure}. In the predicate language the five lower
bounds on the left, at their V\'amos values, imply that at least one
of the five unions on the right has rank four. This separating
implication uses five positive conclusions.

\subsection{The complete profile of one copy}
\begin{theorem}\label{thm:vamos}
Over any infinite field,
\[
 \delta(\Va)=5,\qquad
 w_d(\Va)=d+1,\qquad w_d^*(\Va)=\frac5{5-d}\quad(1\le d\le4).
\]
For $d\ge5$ both widths are infinite.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:four} and \eqref{eq:ingleton} give depth five.
For each $H\in\cH$ keep the four other ranks exact by
Theorem~\ref{thm:four}. Every rank outside $\cH$ is already as large
as permitted by cardinality and total rank. The rank of $H$ must
increase from three to four. Thus this witness, denoted by $N_H$,
has the single excess predicate $p_{H,4}$. Proposition~\ref{prop:min}
gives both widths, just as in Example~\ref{ex:three}. For larger $d$
the failed test is still present.
\end{proof}

\begin{corollary}\label{cor:sharp}
Over any infinite field the least finite obstruction depth among matroid
targets is five. This minimum is attained at each fixed $(n,r)$ with
$r\ge4$ and $n-r\ge4$. If $b$ prescribed ranks are required of every
witness, $0\le b\le4$, any further $4-b$ ranks can still be matched.
This guarantee is sharp for each $b$.
\end{corollary}
\begin{proof}
Adjoin $r-4$ coloops with set $J$ and $n-r-4$ loops to $\Va$. If a
dominating witness is exact on all five sets $H\cup J$, contraction
of $J$ followed by restriction to the original eight elements gives
a witness exact on $\cH$. Indeed $J$ remains independent, and the
contracted rank $h'(X)=h(X\cup J)-|J|$ is at least $r_{\Va}(X)$ on
each original subset, with equality on $\cH$. Its total rank is at
most four by the total rank of $h$, hence exactly four. This is impossible. For the background
assertion apply Theorem~\ref{thm:four} to the combined list. Choosing
any $b$ of the five sets in \eqref{eq:letters} as background makes the
other $5-b$ jointly impossible. The same example makes both bounds
of Corollary~\ref{cor:split} sharp. Its only nonempty proper cyclic
flats are the five circuit-hyperplanes in $\cH$, since any other
proper flat is independent. Its bases are specified by the five
constraints $|B\cap H|\le3$ for $H\in\cH$.
\end{proof}

\section{Fixed depth and exponential covering width}\label{sec:sum}
Fix an infinite field $K$ and put $M_t=\Va^{\oplus t}$ on disjoint
blocks $E_1,\ldots,E_t$. The target rank of $X$ is the sum of the
ranks of $X\cap E_i$ in the copies of $\Va$. The source consists of
all $K$-representable ranks of total rank $4t$ on this ground set.
In particular there are no prescribed ranks on the blocks.

\subsection{What must a cover recover?}\label{sec:comparison}
Choose distinct $H,H'\in\cH$. The independent sets of $M_t$ are
exactly the sets independent in both $N_H^{\oplus t}$ and
$N_{H'}^{\oplus t}$. Indeed, in one block $N_H$ adds only $H$ to
the independent sets of $\Va$, and the direct sum tests independence
block by block. Yet for $t=2$, the set formed from $H$ in block one
and $H'$ in block two has rank six in $M_2$ and seven in each of
these two witnesses. Taking the minimum of their ranks loses information.

There is also a short flat cover in the sense of
Pendavingh and van der Pol \cite{pendavingh}. A flat $F$ covers a
nonbasis $X$ of size $4t$ when $|X\cap F|>r_{M_t}(F)$. Take the $t$
blocks and the five local circuit-hyperplanes in each block. These
are flats of the direct sum. Either a block contains more than four
elements of $X$, or every block contains four and one local four-set
is a nonbasis. Thus $6t$ flats suffice. Recovering every
subset rank as a pointwise minimum requires at least $(5/4)^t$
linear witnesses by Theorem~\ref{thm:powers}, proved below.

\subsection{Contraction and the upper bounds}
For a matroid with rank function $f$, call a basis $B$ \emph{adapted}
to $A$ if $|B\cap A|=f(A)$. Equivalently, $B\cap A$ is a basis of
the restriction to $A$.

\begin{lemma}[Simultaneous contraction]\label{lem:contract}
Let $h$ be a representable rank dominating the direct sum of matroids
with ranks $f,g$ on disjoint sets $E',E''$, with
$h(E'\cup E'')=f(E')+g(E'')$. For a basis $B$ of the first matroid
contract $B$ and restrict to $E''$, obtaining $h_B$. Then $h_B$ is a
representable rank dominating $g$ with the same total rank as $g$.
For every $A\subseteq E'$ to which $B$ is adapted and every
$X\subseteq E''$,
\begin{equation}\label{eq:contract}
 0\le h_B(X)-g(X)\le h(A\cup X)-f(A)-g(X).
\end{equation}
\end{lemma}
\begin{proof}
Domination gives $h(B)=|B|=f(E')$, so
$h_B(X)=h(B\cup X)-|B|\ge g(X)$, with equality at $E''$ by total
rank. Quotienting by the span of the columns of $B$ preserves
representability. For an adapted basis,
\[
 h(B\cup X)\le h(A\cup X)+|B\setminus A|
              =h(A\cup X)+|B|-f(A),
\]
which proves \eqref{eq:contract}.
\end{proof}

If all five sets in the first block were matched, contracting a basis
of the other blocks would preserve the five equalities by
Lemma~\ref{lem:contract} with $A=\varnothing$. This contradicts the
incompatibility of the specific five sets proved in Section~\ref{sec:five}. Theorem~\ref{thm:four} gives the reverse
bound, so $\delta(M_t)=5$.

For $1\le d\le4$, use all $5^t$ direct sums of the witnesses $N_H$
from Theorem~\ref{thm:vamos}. For a list of at most $d$ subsets of the
whole ground set, at most $d$ choices of the exceptional $H$ in each
block disagree with a prescribed local rank. Thus at least $(5-d)^t$
direct sums are exact on the entire list. Giving each direct sum weight
$(5-d)^{-t}$ proves
\begin{equation}\label{eq:upper}
 w_d^*(M_t)\le\left(\frac5{5-d}\right)^t.
\end{equation}

\subsection{A distribution on pairs of tests}
View $\cH$ as the vertex set of a wheel. The center is $AB$ and
the cyclic order of the rim is $AC,AD,BD,BC$. Give each spoke weight
two and each rim edge weight three. These weights
make both endpoint distributions uniform. Each vertex has weighted
degree eight, and the total edge weight is $20$. The endpoints of
each edge have a common pair of elements. A basis adapted to both is
obtained by taking this pair and one element from each of the two other
pairs involved. The resulting four-set meets the pairs in sizes
$2,1,1,0$ and is a basis by \eqref{eq:letters}. Fix one such basis
$B_e$ for each undirected edge $e$. Figure~\ref{fig:wheel} shows a
choice for one edge.

\begin{figure}[H]
\centering
\begin{minipage}[c]{.41\linewidth}
\centering\small
\setlength{\unitlength}{1pt}
\begin{picture}(152,112)(-33,-13)
\thicklines
\put(0,0){\line(1,0){86}}\put(0,86){\line(1,0){86}}
\put(0,0){\line(0,1){86}}\put(86,0){\line(0,1){86}}
\thinlines
\put(0,0){\line(1,1){86}}\put(0,86){\line(1,-1){86}}
\put(0,0){\circle*{4}}\put(0,86){\circle*{4}}
\put(86,0){\circle*{4}}\put(86,86){\circle*{4}}
\put(43,43){\circle*{4}}
\put(-14,86){\makebox(0,0){$AC$}}\put(100,86){\makebox(0,0){$AD$}}
\put(-14,0){\makebox(0,0){$BC$}}\put(100,0){\makebox(0,0){$BD$}}
\put(43,59){\makebox(0,0){$AB$}}
\put(43,94){\makebox(0,0){$3$}}\put(43,-8){\makebox(0,0){$3$}}
\put(-8,43){\makebox(0,0){$3$}}\put(94,43){\makebox(0,0){$3$}}
\put(15,61){\makebox(0,0){$2$}}\put(71,61){\makebox(0,0){$2$}}
\put(15,25){\makebox(0,0){$2$}}\put(71,25){\makebox(0,0){$2$}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[c]{.55\linewidth}
\small
For the upper rim edge $e=\{AC,AD\}$, choose any $c\in C$ and $d\in D$.
The basis
\[
 B_e=A\cup\{c,d\}
\]
meets each of $AC$ and $AD$ in exactly three elements. Contracting
this one basis can therefore preserve two simultaneous rank equalities
on the remaining blocks.
\end{minipage}
\caption{The weighted wheel and a basis adapted to both endpoints of one edge.}
\label{fig:wheel}
\end{figure}

Sample an edge proportionally to its weight, then orient it uniformly
to obtain $(i,j)$. Say $e=\{i,j\}$ hits $S$ when $e\cap S\ne\varnothing$.
The following bounds compare the oriented choice with the freedom to
use either endpoint for each requested set.

\begin{lemma}[Weighted wheel]\label{lem:wheel}
For $S,T\subseteq\cH$ with $S\cup T\ne\cH$,
\begin{align}
 \Pr(i\in S,\ j\in T)&\le \tfrac35
     \Pr(e\ \text{hits both }S\text{ and }T),\label{eq:wheel2}\\
 \Pr(i\in S)&\le \tfrac45\Pr(e\ \text{hits }S).\label{eq:wheel1}
\end{align}
\end{lemma}
\begin{proof}
Set $C=S\cap T$ and choose $z\notin S\cup T$. Let $w$ be the weight
internal to $C$, $p$ the weight between $z$ and $C$, and $D$ the
weight of edges hitting $C$. We claim
\begin{equation}\label{eq:weight}
 5(w-p)\le D.
\end{equation}
For $|C|\le1$ we have $w=0$. For $|C|=2$, $w\le3$ and $p\ge2$,
since each vertex has at most one nonneighbor among the other vertices.
Then $D=16-w\ge13$. For $|C|=3$, let $a\in\{0,2,3\}$ be the weight
between the two outside vertices, taking zero for a missing edge.
The degree sums give $w=4+a$, $p=8-a$, $D=20-a$. Thus $w-p\le2$
and $D\ge17$. Finally, for $|C|=4$ we have $(w,p,D)=(12,8,20)$,
giving equality.

Let $Q$ be the weight of edges hitting both $S$ and $T$. Count each
successful orientation with the weight of its edge. Edges internal to
$C$ contribute twice. Edges from $C$ to the outside of $S\cup T$
contribute zero, and every other edge hitting both contributes once.
The successful weight is therefore at most
$Q+w-p\le Q+D/5\le6Q/5$, since every edge hitting $C$ hits both sets. Dividing by the total oriented weight $40$
proves \eqref{eq:wheel2}, since the probability of hitting both is
$Q/20$. Taking $T=S$ gives \eqref{eq:wheel1} by the identity
\[
 2\Pr(i\in S)=\Pr(e\ \text{hits }S)+\Pr(i\in S,\ j\in S).
 \qedhere
\]
\end{proof}

\subsection{A uniform bound for an arbitrary representation}
For $d=1,2$, sample independent oriented edges in all $t$ blocks.
The first test set is the union of the first endpoints, each interpreted
as a four-subset in its block. For $d=2$ the second test set is the
union of the second endpoints. This distribution on lists of $d$ sets
does not depend on the witness.

\begin{proposition}\label{prop:decay}
For any same-rank representable dominator $h$ of $M_t$, the probability
of exactness on all $d$ sampled sets is at most $((5-d)/5)^t$.
\end{proposition}
\begin{proof}
Induct on $t$, with probability one for the empty direct sum. Fix all
sampled edges and orientations after the first block. Write
$X_1,\ldots,X_d$ for the resulting unions in these remaining blocks,
and $g$ for the rank of their target direct sum. For each list position $a\in\{1,\ldots,d\}$ put
\[
 S_a=\{H\in\cH:h(H\cup X_a)=3+g(X_a)\}.
\]
We first show that $\bigcup_a S_a$ is a proper subset of $\cH$. The union of the adapted
bases $B_{e_b}$ for the sampled edges $e_b$ in blocks $b=2,\ldots,t$ is a basis adapted to
every $X_a$. Contract it in $h$ and restrict to the first block.
By Lemma~\ref{lem:contract} the resulting witness is exact
on $\bigcup_a S_a$, which cannot be $\cH$ by Section~\ref{sec:five}.

Write $R$ for the sampled data in the remaining blocks, and $e$ for
the first undirected edge. Given $R$, success means that the first
endpoint is in $S_1$ and, for $d=2$, the second is in $S_2$. Let $L$
be the event that $e$ hits every $S_a$. Lemma~\ref{lem:wheel} gives
\[
 \Pr(\text{success}\mid R)\le\frac{5-d}{5}\Pr(L\mid R).
\]
Averaging gives $\Pr(\text{success})\le((5-d)/5)\Pr(L)$. To estimate
$\Pr(L)$ we condition in the opposite order.

\Needspace{7\baselineskip}
\noindent Now fix the first undirected edge $e$ and let the remaining blocks
vary. Contract $B_e$ in $h$ and restrict to the remaining blocks.
The resulting witness $h_{B_e}$ is fixed independently of their
samples. Whenever $e$ hits every $S_a$, choose $H_a\in e\cap S_a$
for each $a$. The same $B_e$ is adapted to all the $H_a$, even if
two choices coincide. Applying \eqref{eq:contract} to each
$H_a\cup X_a$ shows that $h_{B_e}$ is exact on every $X_a$.
The remaining samples are independent of $e$, so induction gives
$\Pr(L\mid e)\le((5-d)/5)^{t-1}$. Averaging over $e$ and using the
preceding inequality completes the induction.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:powers}]
Lemma~\ref{lem:round} and Proposition~\ref{prop:decay} give the reverse
of \eqref{eq:upper} at orders one and two. To bound the integral width
we may use ordered lists of length $d$, padding with $\varnothing$
as needed. By Lemma~\ref{lem:tests} at most $2^{8td}$ such tests suffice.
Writing $b_d=5/(5-d)$, rounding yields
\[
 b_d^t\le w_d(M_t)\le
 \left\lceil b_d^t(1+8td\log 2)\right\rceil .
\]
Taking $t$-th roots proves the claimed limits.
\end{proof}

\paragraph{A check with two blocks.}
For $t=2$ let $x_{ij}$ be one if a witness is exact on the union of
letter $i$ in the first block and letter $j$ in the second, and zero
otherwise. By Lemma~\ref{lem:contract}, two rows adjacent in the wheel
must have a common zero column. Indeed, contracting a basis adapted to
the two row labels would otherwise give all five equalities in the
second block. The transposed condition also holds. Among all $2^{25}$
binary matrices, $3{,}887{,}809$ satisfy these necessary conditions.
The maximum fraction of ones is $16/25$ and the maximum success
probability for two independently oriented wheel edges is
$576/1600=9/25$. The \LaTeX{} source includes this enumeration and a check of
Lemma~\ref{lem:wheel} on all $781$ admissible ordered pairs $(S,T)$. No realizability
assumption is made about the matrices satisfying the conditions.

\section{Scope and conclusions}\label{sec:scope}
Over an infinite field the first four closures in the language of lower
rank bounds have a simple description. The first imposes normalization and the increment
bounds. The second adds submodularity. The third and fourth add no
further restriction. The fifth excludes the V\'amos matroid. This
identifies the first possible failure of simultaneous interpolation,
without classifying all infeasible five-set families.

The direct sums distinguish the size of a smallest obstruction from the
number of witnesses needed below that size. Even at orders three and
four one can obtain lower bounds by combining the distributions in
Proposition~\ref{prop:decay}. Independently sample a single set and
a pair for order three, or two pairs for order four. For a fixed witness,
exactness on the combined list requires success on both independent
samples. Its probability is at most $(12/25)^t$ or $(9/25)^t$,
respectively. Lemma~\ref{lem:round} and \eqref{eq:upper} give
\[
 (25/12)^t\le w_3^*(M_t)\le (5/2)^t,\qquad
 (25/9)^t\le w_4^*(M_t)\le 5^t .
\]

There is a concrete obstacle to extending the exact two-set argument.
No basis of $\Va$ is adapted to three distinct members of $\cH$.
Two disjoint members would already require six basis elements. Three
pairwise intersecting members form a triangle or a star when viewed
as edges on the four pairs $A,B,C,D$. In a triangle each basis element
is counted at most twice. In a star at most two elements are counted
three times and the rest at most once. Either way the total is at most
eight, while adaptation requires nine. Closing the gap in the displayed
bounds would require another argument. These widths count witnesses in a fixed language. They do not
measure proof length.

\Needspace{15\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

% References follow the declarations.
\Needspace{10\baselineskip}

\end{document}